\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{012}
\newcommand{\PLversion}{1.0.5}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Cyclic Incidence Error and Five-Cycle Symmetry for a Four-Design on Thirteen Points},pdfauthor={Troy Valiyaparampil},
  pdfsubject={Restrictions on a simple four-design on thirteen points and the least positive squared incidence error among cyclic families.},
  pdfkeywords={simple design, cyclic design, incidence, automorphism, subset reconstruction, MSC 05B05, 05E18}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\B}{\mathcal B}
\title{Cyclic Incidence Error and Five-Cycle Symmetry\\for a Four-Design on Thirteen Points}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\smallskip}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
Can 286 distinct six-subsets of thirteen points cover every four-subset
exactly six times? We prove that a design with these parameters admits
no automorphism consisting of a single five-cycle. For every five-set $C$,
at least six four-sets disjoint from $C$ have all their covering blocks
meeting $C$. Any such design shares an even number of blocks with each
of two classical cyclic five-designs. For families developed
from 22 distinct six-subset orbits of $\Z/13\Z$, we determine the
least positive sum of squared deviations from six, counted once per
four-subset orbit. It is six. A family attaining it covers every triple
exactly twenty times. Of the 715 four-subsets, 637 have the target
multiplicity, while the other 78 miss by one. These theorems leave both
the zero-error case and unrestricted existence undecided.
\end{abstract}
\PLsubjects{simple design, cyclic design, incidence, automorphism, subset reconstruction}{05B05, 05E18}

\section{Related work and the design question}

A simple $4$-$(13,6,6)$ design is a family $\B$ of distinct six-element
subsets, called blocks, of a thirteen-point set $X$. Each four-element
subset of $X$ must lie in six blocks. For $S\subseteq X$, let
$d(S)=|\{B\in\B:S\subseteq B\}|$. Counting incident four-sets and
blocks through a fixed $s$-set gives, for $0\le s\le4$,
\[
 d(S)=\lambda_s
 =6\binom{13-s}{4-s}\big/\binom{6-s}{4-s},
 \qquad
 (\lambda_0,\lambda_1,\lambda_2,\lambda_3,\lambda_4)
 =(286,132,55,20,6).
\]

McKay and Radziszowski identify existence at these parameters as a
remaining problem in their paper ruling out $4$-$(12,6,6)$ designs
\cite[\S6]{mckay}. Kreher and Radziszowski posed the related
$5$-$(14,7,6)$ existence question \cite[Problem~4]{basis}.
Their cyclic $5$-$(13,6,4)$ designs have 858 blocks and cover a four-set
eighteen times \cite{kreher}. Pav\v{c}evi\'c and Tabak still listed
$4$-$(13,6,6)$ among the open parameter sets in 2022 \cite{mtns}.
Sections~2 and~3 encode a block disjoint from a fixed five-set by the
two points it omits among the other eight. The first argument uses the
symmetry of a five-cycle. The second applies to every five-set.
Section~4 gives a separate parity restriction on common blocks with two
known designs. Sections~5 and~6 turn to cyclic families, bounding the
first positive error and exhibiting a family that attains it.

\begin{theorem}\label{thm:five}
A simple $4$-$(13,6,6)$ design has no automorphism that acts on five
points as a cycle and fixes the other eight points.
\end{theorem}

For the second result take $X=\Z/13\Z$. Develop a six-set by adding
each of the thirteen residues to all its entries. Every nonzero translation
generates the group, so every nonempty proper subset has thirteen distinct
translates. Choose 22 distinct
translation orbits of six-sets, giving 286 blocks. There are 55
translation orbits of four-sets. For any representative $Q_i$ of
the $i$th orbit put $e_i=d(Q_i)-6$ and define
\begin{equation}\label{eq:error}
 E=\sum_{i=1}^{55}e_i^2 .
\end{equation}
All four-sets in an orbit have the same multiplicity. Summing over
the 715 individual four-sets instead gives $13E$.

\begin{theorem}\label{thm:gap}
Every such choice of 22 orbits has $E=0$ or $E\ge6$. There is a
choice with $E=6$ whose developed blocks form a simple $3$-$(13,6,20)$
design.
\end{theorem}

\section{An automorphism with eight fixed points}

Figure~\ref{fig:pairs} shows the encoding and the graph
used in the next section.

\par\smallskip\noindent
\begin{minipage}{\linewidth}\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(446,72)
\PLat{101}{65}{One block in \(F\)}
\PLat{336}{65}{A graph with six independent four-sets}
\PLbar{8}{19}{136}{21}{ice}
\PLbar{11}{12}{82}{1.2}{sea}
\PLbar{154}{29}{22}{1.6}{hot}
\PLat{52}{5}{\(Q\)}\PLat{165}{5}{missing pair}
\PLat{22}{48}{\(0\)}\PLdot{22}{30}{sea}{5}
\PLat{44}{48}{\(1\)}\PLdot{44}{30}{sea}{5}
\PLat{66}{48}{\(2\)}\PLdot{66}{30}{sea}{5}
\PLat{88}{48}{\(3\)}\PLdot{88}{30}{sea}{5}
\PLat{110}{48}{\(4\)}\PLdot{110}{30}{sea}{5}
\PLat{132}{48}{\(5\)}\PLdot{132}{30}{sea}{5}
\PLat{154}{48}{\(6\)}\PLdot{154}{30}{hot}{5}
\PLat{176}{48}{\(7\)}\PLdot{176}{30}{hot}{5}

\PLbar{219}{4}{1}{63}{ice}
\PLbar{240}{30}{54}{1}{sea}
\PLbar{322}{19}{38}{1}{sea}
\PLbar{390}{30}{32}{1}{sea}
\put(0,0){\PLpaint{sea}{\linethickness{1.1pt}\qbezier(322,19)(331.5,34.5)(341,50)}}\put(0,0){\PLpaint{sea}{\linethickness{1.1pt}\qbezier(341,50)(350.5,34.5)(360,19)}}
\PLdot{240}{30}{hot}{5}\put(240,30){\circle{9}}
\PLdot{267}{30}{sea}{5}
\PLdot{294}{30}{hot}{5}\put(294,30){\circle{9}}
\PLdot{322}{19}{sea}{5}
\PLdot{341}{50}{hot}{5}\put(341,50){\circle{9}}
\PLdot{360}{19}{sea}{5}
\PLdot{390}{30}{hot}{5}\put(390,30){\circle{9}}
\PLdot{422}{30}{sea}{5}

\PLat{267}{5}{\(1\)}\PLat{341}{5}{\(3\)}\PLat{406}{5}{\(2\)}
\end{picture}
\figtitle{fig:pairs}{Left, the edge \(67\) lies outside \(Q\), so its block covers \(Q\).
Right, the ringed vertices form one independent four-set. There are \(1\cdot3\cdot2=6\)
choices in this graph.}
\end{minipage}
\begin{proof}[Proof of Theorem~\ref{thm:five}]
Let $C$ be the five moving points and let $F=X\setminus C$.
Inclusion--exclusion shows that the number of blocks contained in $F$ is
\[
 286-5\cdot132+10\cdot55-10\cdot20+5\cdot6-d(C)=6-d(C).
\]
Represent each such block by the pair it misses in $F$. These pairs
are the edges of a simple graph $H$ on eight vertices with at most six edges.
For example, label \(F=\{0,\ldots,7\}\). The block omitting
\(\{6,7\}\) contains \(Q=\{0,1,2,3\}\). In general, a block inside
\(F\) contains \(Q\) exactly when its missing pair lies in
\(F\setminus Q\). We can therefore count these blocks by looking at
the edges of \(H\) among the four points outside \(Q\).

Take any four-set $Q\subset F$. Its six incident blocks are permuted
by the five-cycle. Each orbit of size greater than one has size five.
An invariant block through $Q$ must be contained in $F$, since
including one point of $C$ would require all five. Thus the number of
invariant blocks through $Q$ is $1$ modulo $5$. This number is the
number of edges spanned by $F\setminus Q$. Each four-set of $F$
therefore spans one or six edges.

If a four-set spans six edges, it contains every edge of the graph,
and its complementary four-set spans none. Hence each four-set spans
one edge. Counting pairs consisting of an edge and a four-set that
contains it gives $\binom84=|E(H)|\binom62$. This would make
$70$ divisible by $15$.
\end{proof}

Kreher, de Caen, Hobart, Kramer and Radziszowski excluded elements
of order five in the automorphism group at the twelve-point parameters
\cite[Theorem~A5]{kreher12}. The replication numbers change on
thirteen points. Theorem~\ref{thm:five} leaves the cycle type with
two disjoint five-cycles open.

\section{A restriction for every five-set}

\begin{theorem}\label{thm:link}
Let $C$ be any five-set in a simple $4$-$(13,6,6)$ design. At least
six four-sets $Q$ disjoint from $C$ have all six of their incident
blocks meeting $C$.
\end{theorem}

\begin{proof}
Write $F=X\setminus C$. The same inclusion--exclusion count gives
$6-d(C)$ blocks contained in $F$, with no assumption on symmetry.
Their missing pairs form a graph $H$ with at most six edges on eight
vertices. For $Q\subset F$, a block contained in $F$ covers $Q$
exactly when its missing pair lies inside $F\setminus Q$. Complementation
in $F$ therefore puts the desired four-sets in bijection with the
independent four-sets of $H$.

Here is the finite calculation. Number the 70 four-sets of eight
vertices. For each of the 28 edges $e$, form the set $A_e$ of indices
whose four-set omits at least one endpoint of $e$. Start with all
70 indices. Choose edges in increasing order, intersecting the surviving
indices with $A_e$ at each step. Every graph with $m$ edges occurs once
at level $m$. Across levels zero through six the search visits
$\sum_{m=0}^6\binom{28}{m}=499178$ graphs. At the last level the
minimum number of surviving indices is six. Deleting edges can only
increase that number. The graph consisting of a three-vertex path, a
disjoint triangle and a disjoint single edge attains six. Its independent
four-sets use the two endpoints of the path, one vertex of the triangle,
and one vertex of the edge.
\end{proof}

The graph bound also follows from Bollob\'as's finite interpolation
inequality for clique counts \cite{bollobas}. The balanced complete
three- and four-partite graphs on eight vertices have respectively
$(21,0)$ and $(24,16)$ as their pairs of edge and four-clique counts.
At 22 edges the interpolated lower bound is $16/3$, hence at least
six four-cliques. Apply this to the complement of $H$, deleting
edges down to 22 if necessary. The graph example attains equality in
the rounded bound. Attainability within a thirteen-point design remains open.

\section{Parity of the intersection with two known designs}

On the labelled points $\Z/13\Z$, let $H_2$ and $H_3$ be the cyclic
$5$-$(13,6,4)$ designs of Kreher and Radziszowski
\cite[Tables~II and~III]{kreher}. Their block families partition all
$\binom{13}{6}=1716$ six-sets.

\begin{theorem}\label{thm:hostparity}
For every simple $4$-$(13,6,6)$ design $\B$ on these points, both
$|\B\cap H_2|$ and $|\B\cap H_3|$ are even. If $\B$ is invariant
under translation, each intersection contains an even number of
translation orbits of blocks.
\end{theorem}

\begin{proof}
Represent a set $S$ by the integer $\sum_{i\in S}2^i$.
Let $\mathcal T$ consist of all translates of the seventeen four-sets in Table~\ref{tab:host}.
\[
\begin{array}{rrrrrrrrr}
15&23&89&135&139&153&165&195&197\\
201&269&277&281&291&297&325&393
\end{array}
\]
\datatitle{tab:host}{Masks for the parity test. The first, \(15=1+2+4+8\), represents \(\{0,1,2,3\}\).}
For each six-set $B$, count the members of $\mathcal T$ contained in
$B$. The count is odd exactly when $B\in H_2$. This finite identity
can be checked directly: develop the 17 masks modulo thirteen and,
for each of the 1716 six-sets, examine its fifteen four-subsets.
Their count in $\mathcal T$ has the same parity as the membership
indicator obtained by developing the 66 starters of Table~II.
Both the independent checker and the Lean certificate verify the identity.

Summing over $B\in\B$ and exchanging the order of summation gives
\[
 |\B\cap H_2| \equiv \sum_{Q\in\mathcal T}d(Q)
 = 6|\mathcal T| \equiv 0 \pmod 2 .
\]
The second intersection is even because the two counts sum to 286.
For a translation-invariant design each common orbit contributes
thirteen blocks, so the parity of the block count equals that of
the orbit count.
\end{proof}

\section{A gap in cyclic incidence error}

A nonzero error below six would have at most two positive units and
two negative units. We will distinguish all pairs of orbits by
counting triples, so that these units cannot cancel.

For a triple $T$ and a four-set orbit $\mathcal O_i$, let $v_i(T)$ be
the number of members of $\mathcal O_i$ containing $T$, reduced
modulo three. It suffices to take one $T$ from each of the 22 triple
orbits. Regard $v_i$ as a vector over $\mathbb F_3$ with 22 coordinates.

The finite calculation used below has the following reproducible form.
Order subsets by the integer $\sum_{x\in S}2^x$ and keep the
smallest translate of each four-set and each triple. For every pair
$(i,j)$ with $i\le j$, compute $v_i+v_j$ modulo three. This gives
$\binom{56}{2}=1540$ different vectors. The calculation in
\texttt{TripleDeck.lean} encodes each vector in base three and
checks distinctness by partitioning the keys on successive binary digits.
An independent calculation constructs the incidence counts from
ordinary subsets and checks all the pairs with exact integer arithmetic.
Radcliffe and Scott's reconstruction of an individual subset of a
prime cycle from its integer triple deck is a related result
\cite[Theorem~3]{radcliffe}. The calculation here compares pair sums
after reduction modulo three.

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:gap}]
The total number of block--four-set incidences is
$286\binom64=715\cdot6$. Dividing by the orbit size gives $\sum_i e_i=0$.
For a fixed triple $T$, a block through $T$ has three four-subsets
through $T$. The ten four-sets extending $T$ have reference
multiplicity six each. Hence
\[
 \sum_{Q\supset T,\, |Q|=4}(d(Q)-6)=3d(T)-60
 \qquad\text{and}\qquad
 \sum_i e_i v_i=0\quad\text{in }\mathbb F_3^{22}.
\]
If $0<E<6$, all nonzero errors must have absolute value one. Indeed,
a coordinate of absolute value two contributes four, and opposite
errors totaling two contribute at least two more. Because the errors
sum to zero, there are either one or two positive units, matched by
the same number of negative units on disjoint coordinates. One unit
of each sign would give $v_i=v_j$ for $i\ne j$, contradicting the
distinct pair sums after adding $v_i$ to both sides. Two units of
each sign would directly give equal sums from two different pairs.
This proves the gap.
\end{proof}

\section{A family attaining six}

Use hexadecimal digits for points, so that $\mathrm A$ denotes $10$.
Each entry in Table~\ref{tab:start} specifies one starter. Develop
each entry under addition modulo thirteen.
\[
\begin{array}{llllll}
\mathtt{034689}&\mathtt{012348}&\mathtt{023678}&\mathtt{013679}&\mathtt{045678}&\mathtt{01457A}\\
\mathtt{012578}&\mathtt{012689}&\mathtt{012356}&\mathtt{02467A}&\mathtt{01468A}&\mathtt{012469}\\
\mathtt{014789}&\mathtt{02358A}&\mathtt{035679}&\mathtt{013467}&\mathtt{024567}&\mathtt{024579}\\
\mathtt{013457}&\mathtt{012579}&\mathtt{013458}&\mathtt{034589}
\end{array}
\]
\datatitle{tab:start}{The \(22\) starters. For instance \(034689\) denotes \(\{0,3,4,6,8,9\}\).}
The resulting 286 blocks are distinct. Counting containment for
each of the $\binom{13}{3}=286$ triples gives multiplicity twenty.
Table~\ref{tab:four} gives the four-set counts.
\[
\begin{array}{c|rrr}
\text{multiplicity} &5&6&7\\ \hline
\text{physical four-sets}&39&637&39\\
\text{translation orbits}&3&49&3
\end{array}
\]
\datatitle{tab:four}{Four-set frequencies before and after grouping by translations.}
Thus \eqref{eq:error} gives $E=3+3=6$, which completes the proof
of Theorem~\ref{thm:gap}. A tabu search found the starters.
Verification requires only the displayed sets and exact counts.

\section*{Concluding remarks}
The two occurrences of six have different meanings. Figure~\ref{fig:pairs}
attains the graph bound, but its realization inside a design is unknown.
The cyclic family in Table~\ref{tab:start} attains the least \emph{positive}
error. It leaves both the case \(E=0\) and the unrestricted existence
question unresolved.

\section*{Verification}

The formal development represents the points by thirteen bit
positions. A six-set contains a four-set exactly when masking it by
the four-set returns the four-set. The five-cycle proof collects
the equations for the 36 possible completions of a four-set under
rotation of the five moving coordinates. The equations force all
28 six-sets on the eight fixed points into the family, then force
more than six blocks through another four-set. A relabeling argument
transfers the contradiction to an arbitrary thirteen-point type.
The proof of Theorem~\ref{thm:link} transfers the eight-point bound to
the complement of any five-set in the original design. For cyclic
families the kernel checks the double counts, the modular obstruction,
the full positive-error dichotomy and its attaining example.

The \href{https://github.com/troytsv/project-lemma/tree/simple-four-design-v1.0.5/problems/012-simple-four-design}{tagged source} contains the contracts.
For Tables~\ref{tab:host}--\ref{tab:four}, run
\texttt{check\_host\_parity.py} and \texttt{check\_cyclic.py}
in \texttt{checks/}. Historical priority for these partial results is uncertain.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/simple-four-design-v1.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation. AI systems in OpenAI Codex developed the arguments, carried out the finite checks, wrote the Lean formalization and drafted the paper. Separate implementations reproduced the finite checks.

\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}